\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amsthm,amssymb}
\usepackage{mathpazo}

\usepackage{microtype,booktabs}
\usepackage[margin=30mm,top=28mm,bottom=29mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{RGB}{22,67,95}
\usepackage[colorlinks=true,allcolors=ink,
  pdfauthor={Patrick Farrell},pdftitle={Two pairs of reversal masks for Hadamard matrices of orders 20m and 28m}]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\ind}[1]{[\,#1\,]}
\newcommand{\Z}{\mathbb Z}
\newcommand{\tp}{^{\mathsf T}}
\newcommand{\contributor}{Patrick Farrell}
\begin{document}
\thispagestyle{plain}

\begin{center}
  {\LARGE\bfseries Two pairs of reversal masks for\\[3pt]
    Hadamard matrices of orders \(20m\) and \(28m\)\par}
  \vspace{.7em}
  {\itshape\contributor}
\end{center}

\begin{abstract}
Schumer used two coupled Plotkin arrays to construct Hadamard matrices
of orders \(20m\) and \(28m\) from four complementary sign sequences
of length \(m\) that change sign at the same positions under reflection.
We show that agreement within two pairs suffices. In both arrays the
incidence graph of even and odd labels consists of two disjoint copies
of \(K_{2,2}\). Each component requires one common reversal mask, and
the two masks can differ. We give a direct correlation proof over finite
abelian groups and a length-eleven example in which no three masks can
be made equal by independent translations. We separate the two existence questions
in a fixed multiplier class, give an infinite family of separating inputs
and construct a border for both parities of the input length.
\end{abstract}

\section{The two-pair criterion}

Let \(G\) be a finite abelian group of order \(m\).
The functions \(f_0,\ldots,f_3\colon G\to\{\pm1\}\) are
\emph{complementary} if their periodic autocorrelations satisfy
\begin{equation}\label{eq:p}
  P(d)=\sum_{\ell=0}^3\sum_{u\in G} f_\ell(u)f_\ell(u+d)
       =4m\ind{d=0}\qquad(d\in G),
\end{equation}
where brackets denote indicators. For \(h\in G\) define the
\emph{reversal mask} \(r_\ell(u)=f_\ell(u)f_\ell(h-u)\).
The mask is \(+1\) where the sign survives reflection and \(-1\) where it changes.

\begin{theorem}\label{thm:pair}
Suppose the four functions are complementary. If for some \(h\in G\)
the functions can be numbered so that
\begin{equation}\label{eq:masks}
                r_0=r_1,\qquad r_2=r_3,
\end{equation}
then there are Hadamard matrices of orders \(20m\) and \(28m\).
For either of the two fixed substitutions in \S2, conditions
\eqref{eq:p} and \eqref{eq:masks} are also necessary.
\end{theorem}

Here a Hadamard matrix of order \(n\) is an \(n\times n\) sign matrix
\(M\) with \(MM\tp=nI_n\). The theorem is conditional on the four
functions. It requires no restriction on the parity of \(m\) and no
choice of a half of \(h\).

Schumer \cite[Remark~4.2 and \S9]{S} put two Plotkin arrays of Holzmann and
Kharaghani \cite[Theorem~1 and Tables~5 and~6]{HK} in coupled form
and obtained these orders when all four masks coincide. We retain his
arrays and substitution. The change is to permute the even and odd
labels independently before substituting. The resulting \(2+2\)
condition differs from the \(3+1\) condition in Schumer's order-\(12m\)
theorem \cite[Theorem~4.1(a)]{S}. This leaves open the question in
\cite[\S9]{S} of finding coupled arrays of orders \(40\) and \(56\)
for the \(3+1\) condition.

For a fixed reflection, \eqref{eq:masks} is easy to impose before
testing complementarity. Write the words as \(f,fs,g,gv\), with
pointwise products and \(s,v\) any reflection-invariant sign functions.
This describes exactly the allowed quadruples, since \(r_0=r_1\) is
equivalent to the reflection invariance of \(s=f_0 f_1\), and likewise
for the other pair.

A familiar special case comes from cyclic Goethals--Seidel families of
type \((kkss)\), which give \(G\)-matrices \cite[\S1]{DK}. At \(h=0\)
the two skew words have mask \(-1\) away from zero and \(+1\) at zero.
The two symmetric words have constant mask \(+1\).

\newpage
\section{Which labels must agree?}

Fix \(t=5\) or \(7\) and put \(n=4t\). Use the \(n\times n\) cell
table of \cite[Proposition~9.1]{S} for the coupled design of order
\(8t\). The source files are
\href{https://hexagonmath.org/src/2612.04079v2}{\texttt{anc/coupled40.json}
and \texttt{anc/coupled56.json}}. Each cell has two labels,
\texttt{even} and \texttt{odd}, and four signs \(A,B,C,D\).
Set \(a=A,\ c=C,\ \delta=AD\). Then \(B=-c\delta\) and \(D=a\delta\).

Count cells by their even label (rows) and odd label (columns), in
file order \(1,2,3,4\). The two incidence matrices are
\[
 N_5=\begin{pmatrix}
 0&40&60&0\\40&0&0&60\\0&60&40&0\\60&0&0&40
 \end{pmatrix},\qquad
 N_7=\begin{pmatrix}
 0&0&140&56\\140&56&0&0\\56&140&0&0\\0&0&56&140
 \end{pmatrix}.
\]
Join an even label to an odd label whenever the corresponding entry
is positive. In \(N_5\), for instance, rows \(1,3\) meet just columns
\(2,3\) and rows \(2,4\) meet just columns \(1,4\). In each graph the
two components are complete bipartite graphs \(K_{2,2}\).

Assign the following sequence indices to the four labels on each side.
Each tuple lists the images of \(1,2,3,4\) in that order.
\begin{center}
\begin{tabular}{ccc}
\toprule
\(t\)& Even labels \(e\)& Odd labels \(o\)\\
\midrule
5 & \((0,2,1,3)\) & \((2,0,1,3)\)\\
7 & \((0,2,3,1)\) & \((2,3,0,1)\)\\
\bottomrule
\end{tabular}
\end{center}
Thus \(e_{ij},o_{ij}\) belong to the same pair in every cell.
These independent permutations simply rename the eight indeterminates
of the orthogonal design.

Split each word into two integer-valued functions
\[
 u_\ell(w)=\frac{f_\ell(w)+f_\ell(h-w)}{2},\qquad
 u_{4+\ell}(w)=\frac{f_\ell(w)-f_\ell(h-w)}{2}
 \quad(0\le\ell<4).
\]
The first equals \(f_\ell(w)\) where \(r_\ell(w)=1\) and zero elsewhere.
The second equals \(f_\ell(w)\) where \(r_\ell(w)=-1\) and zero elsewhere.
For \(1\le i,j\le n\) and \(x,y\in G\), define
\begin{equation}\label{eq:m}
 M_{(i,x),(j,y)}=a_{ij}u_{e_{ij}}(w)+c_{ij}u_{4+o_{ij}}(w),
 \qquad w=\delta_{ij}y-x.
\end{equation}

Exactly one summand is nonzero if and only if the two masks at \(w\)
agree. If they differ, the entry is \(0\) or \(\pm2\). As \(y\) varies,
\(w\) covers \(G\), so a whole block consists of signs precisely when
the two endpoint masks agree as functions. Equality propagates along
paths. For these assignments the exact sign condition is therefore
\eqref{eq:masks}.

\paragraph{Size of the input class.}
Suppose \(w\mapsto h-w\) has \(b\) two-element orbits. On each such
orbit, choose the four values at one point. The four masks determine
the values at the other point. A common mask permits two choices
on the orbit, and \eqref{eq:masks} permits four. At fixed points every
mask is positive. For a fixed pairing, the number of sign quadruples
therefore grows by a factor \(2^b\) before imposing \eqref{eq:p}.
For odd \(m\) there is exactly one fixed point, so \(b=(m-1)/2\).

\newpage
\section{Orthogonality by correlations}

For \(0\le p<8\) put \(\varepsilon_p=1\) for \(p<4\) and \(-1\)
otherwise. Then \(u_p(h-w)=\varepsilon_pu_p(w)\). Write
\(b_{ijp}=a_{ij}\ind{p=e_{ij}}+c_{ij}\ind{p=4+o_{ij}}\).
For fixed block rows \(i,k\) separate the two directions by setting
\[
 W^\pm_{pq}=\sum_{j\,:\,\delta_{ij}\delta_{kj}=\pm1}
                   b_{ijp}b_{kjq}\qquad(0\le p,q<8).
\]

\begin{lemma}\label{lem:w}
For both tables and all \(i,k,p,q\) one has
\begin{equation}\label{eq:w}
 W^+_{pq}+\varepsilon_p\varepsilon_q W^+_{qp}
   =2t\ind{i=k}\ind{p=q},\qquad W^-_{pq}+W^-_{qp}=0 .
\end{equation}
\end{lemma}

\begin{proof}
Let \(R=\operatorname{diag}(1,-1)\) and put \(B_p=I_2\) for \(p<4\)
and \(B_p=\left(\begin{smallmatrix}0&-1\\1&0\end{smallmatrix}\right)\)
otherwise. With independent variables \(X_0,\ldots,X_7\), the coupled
design \cite[(3), Proposition~9.1]{S} has cells
\[
 L_{ij}=\begin{pmatrix}
 aX_e&-c\delta X_{4+o}\\ cX_{4+o}&a\delta X_e
 \end{pmatrix}
 =\sum_p b_{ijp}X_p B_p R^{(1-\delta)/2},
\]
where we omit \(i,j\) from the labels and signs.
The \(B_p\) commute, \(B_p\tp=\varepsilon_p B_p\), and
\(RB_q\tp=B_q R\). The \((i,k)\) block of \(LL\tp\) is therefore
\[
 \sum_{p,q} X_pX_q B_pB_q
  \big(\varepsilon_q W^+_{pq}I_2 + W^-_{pq}R\big)
   =t\ind{i=k}\Big(\sum_p X_p^2\Big) I_2 .
\]
For \(p\ne q\), compare coefficients of \(X_pX_q\), cancel the
invertible \(B_p B_q\) and use independence of \(I_2,R\).
Multiplying the \(I_2\) coefficient by \(\varepsilon_q\) gives
the first identity. The \(R\) coefficient gives the second.
For \(p=q\), use \(B_p^2=\varepsilon_p I_2\) to get
\(W^+_{pp}=t\ind{i=k}\) and \(W^-_{pp}=0\).
\end{proof}

One can also check \eqref{eq:w} from the two files alone. For each
\(i,k\), start two zero \(8\times8\) matrices. In column \(j\), add
the outer product of the coefficient vectors \(b_{ij},b_{kj}\) to
the matrix selected by \(\delta_{ij}\delta_{kj}\). Each update has
only four nonzero entries. Compare all 64 positions using \eqref{eq:w}.

\begin{proof}[Proof of Theorem~\ref{thm:pair}]
Set \(C_{pq}(d)=\sum_{w\in G}u_p(w)u_q(w+d)\).
Changing \(w\) to \(h-w-d\) gives
\(C_{qp}(d)=\varepsilon_p\varepsilon_q C_{pq}(d)\).
For each \(\ell\), expanding the half-sums and half-differences gives
\[
 C_{\ell\ell}(d)+C_{4+\ell,4+\ell}(d)=
 \tfrac12\sum_w\big(f_\ell(w)f_\ell(w+d)+
 f_\ell(h-w)f_\ell(h-w-d)\big).
\]
The same change of variable identifies the two sums, so
\(\sum_p C_{pp}(d)=P(d)\).

In the product of rows \((i,x),(k,z)\) put \(w=\delta_{ij}y-x\).
The other argument is \(w+x-z\) for equal directions and
\(-w-x-z=h-(w+h+x+z)\) for opposite directions. Thus
\[
 (MM\tp)_{(i,x),(k,z)}=\sum_{p,q}
 \big(W^+_{pq} C_{pq}(x-z)
          +\varepsilon_q W^-_{pq} C_{pq}(h+x+z)\big).
\]
Average with the same sum with \(p,q\) interchanged. The two
coefficients of \(C_{pq}\) at the respective shifts become
\[
 \tfrac12(W^+_{pq}+\varepsilon_p\varepsilon_q W^+_{qp})
 \quad\text{and}\quad
 \tfrac12\varepsilon_q(W^-_{pq}+W^-_{qp}).
\]
By \eqref{eq:w} the second vanishes. For \emph{any} four sign functions,
the first gives
\[
 (MM\tp)_{(i,x),(k,z)} = t\ind{i=k}P(x-z).
\]
Under \eqref{eq:p} this is \(4tm\ind{i=k}\ind{x=z}\), and
\eqref{eq:masks} gives sign entries by \S2.
Conversely, a Hadamard output forces \eqref{eq:masks} by the same sign
test. Setting \(i=k,\ x=d,\ z=0\) forces \eqref{eq:p} since \(t>0\).
\end{proof}

\newpage
\section{A separating example}

Take \(G=\Z/11\Z\) and \(h=0\). The words below start at position
zero. The last five columns give the individual periodic
autocorrelations at the indicated shifts.
\begin{center}
\begin{tabular}{ccrrrrr}
\toprule
\(\ell\)& \(f_\ell\) & 1 & 2 & 3 & 4 & 5\\
\midrule
0 & \verb|+++-+--+-++| & \(-1\)& \(3\)& \(3\)&\(-5\)&\(-1\)\\
1 & \verb|+++--++--++| & \(3\)&\(-5\)&\(-1\)& \(3\)&\(-1\)\\
2 & \verb|+++++--+++-| & \(3\)&\(-1\)&\(-1\)& \(3\)& \(3\)\\
3 & \verb|+++-+--+-+-| & \(-5\)& \(3\)&\(-1\)&\(-1\)&\(-1\)\\
\bottomrule
\end{tabular}
\end{center}
Every column of correlations sums to zero. Autocorrelation is even,
so this checks \eqref{eq:p}. The first two masks are constant \(+1\).
The last two are negative exactly at \(\pm1\). Thus the quadruple
satisfies \eqref{eq:masks} and fails the common-mask hypothesis.

Even allowing each word its own translation cannot make three masks
coincide. Encode the mask about a centre \(c\) by
\[
 D_\ell(c)=\sum_{d=1}^{5}2^{d-1}
       \ind{f_\ell(c+d)\ne f_\ell(c-d)}.
\]
These five bits determine the mask, which is symmetric and positive at
the centre. Evaluating at all eleven centres gives
\begin{align*}
 D_0(G)&=\{0,7,10,18,22,29\},\\
 D_1(G)&=\{0,3,5,13,25,30\},\\
 D_2(G)&=\{1,4,7,8,9,13,14,17,19,24,26\},\\
 D_3(G)&=\{1,14,15,16,18,20,23,25,26,28,30\}.
\end{align*}
No value occurs in three sets. The example separates the hypotheses
even after translations and permutations of the four words.

\section{Distinguishing a class of inputs}

We can also separate the two existence questions if we specify a common
multiplier group, as in the searches discussed in \cite[\S7]{S}.
Write \(s_i=\sum_x f_i(x)\) and normalize each \(f_i(0)=1\). Negating
a whole word affects neither its mask nor its autocorrelation.

\begin{lemma}\label{lem:weights}
Let \(m,d\) be odd. Suppose each word has a multiple of \(d\) negative
entries. Then \(s_i\equiv m\pmod{2d}\). Moreover, equality of the masks
of \(f_i,f_j\) for \(h=0\) implies
\[
                         s_i\equiv s_j\pmod{4d}.
\]
The weight hypothesis holds for words invariant under a group of
multipliers of order \(d\) acting freely away from zero.
\end{lemma}
\begin{proof}
The negative sets have sizes \(w_i\) with \(s_i=m-2w_i\), and in the
multiplier case each is a union of orbits of size \(d\). When the two
masks agree, the set where the words disagree is invariant under negation and
excludes zero. Its size is even since \(m\) is odd. Thus \(w_i-w_j\)
is even and divisible by \(d\), hence divisible by \(2d\).
\end{proof}

\newpage
\begin{theorem}\label{thm:19}
On \(\Z/19\Z\), among quadruples invariant under multiplication by
\(7\), a complementary quadruple with the two paired masks exists.
No complementary quadruple in this class has one common mask for
any shared reflection.
\end{theorem}

\begin{proof}
If the masks agree at parameter \(h\), then each product
\(w=f_0 f_i\) is invariant under \(x\mapsto h-x\). Conjugating this
map by multiplication by \(7\) gives the reflection with parameter
\(7h\). Hence \(6h\) is a period of \(w\). Three times this period
is \(-h\), so \(w(-x)=w(h-x)=w(x)\). We may therefore use
Lemma~\ref{lem:weights} at the origin.

The multiplier group is \(K=\{1,7,11\}\). Complementarity implies
\(\sum_i s_i^2=76\), by summing \eqref{eq:p} over all shifts. Since
\(s_i\equiv1\pmod6\) and \(|s_i|<9\), the only possibilities are
\(-5,1,7\). A common mask forces the sums into one residue class
modulo \(12\). Either all equal \(1\), or every square is at least
\(25\). Neither case has sum of squares \(76\).

For existence, take \(h=0\) and give word \(i\) the value \(-1\) on the
union of the orbits \(aK\) in its row and \(+1\) elsewhere.
The last column lists mask values at \(1,2,4\).
\begin{center}
\begin{tabular}{clrc}
\toprule
\(i\)&Representatives \(a\)&\(s_i\)&Mask\\
\midrule
0&\(1,2,8,10\)&\(-5\)&\((+,-,-)\)\\
1&\(2,10\)&\(7\)&\((+,-,-)\)\\
2&\(4,8,10\)&\(1\)&\((-,+,+)\)\\
3&\(2,5,8\)&\(1\)&\((-,+,+)\)\\
\bottomrule
\end{tabular}
\end{center}
At the same three shifts the pair autocorrelations sum respectively
to \((10,-2,-2)\) and \((-10,2,2)\). All nonzero shifts occur up to
sign and multiplication by \(K\). This verifies both requirements.
\end{proof}

The exclusion concerns this multiplier class. For the witness above,
checking the nineteen centres per word as in \S4 also excludes alignment
of any three masks after independent translations.

\paragraph{An infinite family for shared reflections.}
For odd \(m>1\), no complementary quadruple with constant pointwise
product can have one common mask. Indeed, at any \(d\ne0\), each edge
\(x\to x+d\) contributes a sum of four signs of product \(+1\), hence a
multiple of four. A common mask \(r\) would multiply this contribution
by \(r(x)r(x+d)\) on the reflected edge \(h-x-d\to h-x\).
Distinct paired edges would thus sum to zero modulo eight. The unique
fixed edge, given by \(2x=h-d\), contributes \(4r(x)\), a contradiction.

For instance, take a binary Golay pair \(a,b\) of length \(L=2^k\),
\(k\ge1\) \cite{G}. Starting at \((1),(1)\), concatenate
\((a,b)\mapsto(a\Vert b,a\Vert(-b))\). Cross terms cancel, so
the sum of the aperiodic autocorrelations stays zero at nonzero lags.
On \(\Z/(L+1)\Z\) take
\((a\Vert 1,a\Vert(-1),b\Vert 1,b\Vert(-1))\).
The singleton cross terms cancel in each pair, leaving twice the Golay
sum folded modulo \(L+1\). Both pair products are negative only at \(L\),
fixed by reflection with \(h=L-1\). Thus \eqref{eq:masks} holds and
the fourfold product is constant. These examples distinguish input
conditions without claiming new orders.

\section{A border for both parities}

This analogue of \cite[Theorem~4.1(b)]{S} gives a choice of search
lengths \(m\) and \(m-1\) for the same orders.

\begin{theorem}\label{thm:border}
Assume the paired masks \eqref{eq:masks} and replace \eqref{eq:p} by
\(P(d)=-4\) for every \(d\ne0\). There are Hadamard matrices of
orders \(20(m+1)\) and \(28(m+1)\).
\end{theorem}

\newpage
\begin{proof}
Use the notation of \S2. For a four-vector \(v\) put
\(A(v)_{ij}=a_{ij}v_{e_{ij}}\). Restricting Lemma~\ref{lem:w} to the
even labels and adding the two direction classes gives
\(A(v)A(v)\tp=t\|v\|^2I_n\). In particular, sign vectors produce
Hadamard matrices of order \(n=4t\).

Write \(S=A(s)\) and \(\Pi=I_n\otimes\mathbf{1}_m\), with
\(\mathbf{1}_m\) a column of ones. Summing all shifts now gives
\(\|s\|^2=4m-4(m-1)=4\), so \(SS\tp=nI_n\).
The odd channels sum to zero and the even ones have sums \(s_i\).
Thus \(M\Pi=\Pi S\), and the last row calculation of \S3 gives
\[
                 MM\tp=n(m+1)I_{nm}-n\Pi\Pi\tp .
\]
We need two sign Hadamard matrices \(U,L\) of order \(n\) with
\(UL\tp+SU\tp=0\).

If \(m\) is odd, every \(s_i\) is odd, hence a sign. Take \(U=S\)
and \(L=-S\). If \(m\) is even, one sum is \(\pm2\) and the others
are zero. Put \(u_i=-1\) for \(s_i<0\) and \(u_i=1\) otherwise.
Then \(u\) and \(s-u\) are sign vectors. Take \(U=A(u)\) and
\(L=A(s-u)\). As \(S=U+L\), we have
\[
 UL\tp+SU\tp=SS\tp-LL\tp=0 .
\]
In either case form the sign matrix
\[
             \begin{pmatrix} L&U\Pi\tp\\ \Pi U&M\end{pmatrix}.
\]
The lower diagonal block of its row Gram matrix is
\(n\Pi\Pi\tp+MM\tp\), the upper is \(nI_n+mnI_n\), and the lower
off-diagonal block is \(\Pi(UL\tp+SU\tp)=0\). This proves the claim.
\end{proof}

For a check at even length, take \(G=\Z/10\Z\), \(h=0\), and negative sets
\(\{0,1,4,5\}\), \(\{1,3,4,5,7\}\), \(\{1,2,3,5,6\}\), \(\{1,3,5,6,8\}\).
They give \(s=(2,0,0,0)\) and the required discrepancy at all nine shifts.
At odd length three, four copies of \((+,-,+)\) suffice.

\paragraph{Formal verification.}
The \href{https://github.com/paf0186/math/tree/9088efd8199fadb8e7b5b52d16ea3eda0fd1917b/submitted-lean/two-pair-masks}{archived Lean project}
includes build instructions, data and an axiom audit.
In the namespace \texttt{TwoPair},
\texttt{two\_pair} and \texttt{two\_pair\_iff} prove Theorem~\ref{thm:pair}
with Mathlib v4.35.0.
For each identity in \eqref{eq:w} Lean checks the 64 differences \(d_{pq}\) between the
two sides at once by proving \(\sum_{p,q}d_{pq}256^{8p+q}=0\).
Each \(|d_{pq}|\le 2n+2t<256\), so successive reduction modulo \(256\)
and division by \(256\) force each difference to vanish.
\texttt{Separation} and \texttt{TableBorder} verify Theorems~\ref{thm:19}
and~\ref{thm:border}. The family in \S5 is checked in \texttt{ConstantProduct}.

\paragraph{Data.}
The incidence counts and Lean tables derive from Austin Schumer's
\href{https://hexagonmath.org/src/2612.04079v2}{source data} for
\cite{S} under \href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.
We relabelled variables and converted signs to coefficients and directions.

\paragraph{Use of AI.}
OpenAI Codex developed the two-pair argument and the examples, prepared
the Lean formalization and wrote the paper.

\end{document}